\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[width=5.45in,height=8.18in,headheight=15pt,headsep=16pt]{geometry}
\usepackage{xcolor,fancyhdr,booktabs}
\definecolor{ink}{RGB}{25,57,86}
\definecolor{sea}{RGB}{4,91,105}
\usepackage[colorlinks,allcolors=sea,bookmarksnumbered,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={The complexity of a single bit of the graph automorphism order},pdfauthor={},pdfsubject={Computational complexity and graph theory},pdfkeywords={graph isomorphism, bounded queries, perfect powers, automorphisms, unambiguity}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[thm]{Example}
\newtheorem{remark}[thm]{Remark}
\newcommand{\GI}{\mathsf{GI}}
\newcommand{\GA}{\mathsf{GA}}
\newcommand{\PP}{\mathsf{P}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\UP}{\mathsf{UP}}
\newcommand{\co}{\mathsf{co}}
\newcommand{\LG}{\mathcal{C}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\val}{\nu}

\newcommand{\ind}[1]{\left[ #1 \right]}
\newcommand{\iso}{\cong}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:\nolinkurl{#1}}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{sea}\small\scshape Computational complexity \enspace $\cdot$ \enspace Graph theory\par}
\vspace{12pt}
{\color{ink}\LARGE\bfseries The complexity of a single bit of the graph automorphism order\par}
\end{center}
\begin{abstract}
Is the number of automorphisms of a graph a square? We prove that
this test is complete under polynomial-time many-one reductions for
polynomial time with logarithmically many adaptive graph isomorphism
queries. Even a graph promised to have order $u^2$ or $2u^2$ suffices,
where the order refers to its automorphism group. The same classification
holds for every fixed nontrivial perfect power and every nonconstant
test of the prime exponents modulo a fixed integer that admits
logarithmic-depth evaluation. The reduction can prescribe either of
two power classes. It can also impose diameter two, vertex connectivity
at least $N-N^\epsilon$, and a spanning-tree count in any prescribed residue class
modulo a fixed integer, simultaneously. We separate the role of
the predicate from that of the order by giving a single polynomial-time
test on exponent residues complete for unrestricted polynomial-time
truth-table access. Finally we characterize unambiguous verification
through negative certificates for isomorphism with exact symmetry
information, and through a promise with an exponential gap in orders.
\end{abstract}
\begingroup
\small\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\tableofcontents
\endgroup

\section{The square question}\label{sec:intro}

Write $a(X)=|\Aut X|$ for a finite simple undirected graph $X$.
The two integers $36$ and $72$ are both even. Exactly one is a
square, and the exponent of $2$ alone distinguishes their square
classes. We will arrange the same choice with the common factor
$36$ replaced by the square of an unknown integer. The graph encoding
the choice can be produced without computing that integer.

For a first example take two connected graphs $A,B$ with
$a(A)=a$, $a(B)=b$. Form a disjoint union of an unmarked pair
$A,B$ and a second pair whose members have separate colors. Use a
fresh color for the unmarked pair. With automorphisms required to
preserve colors, the resulting order is
\begin{equation}\label{eq:first}
                     (ab)^2 2^{[A\iso B]} .
\end{equation}
Indeed the only possible extra permutation exchanges the first two
components. The second pair absorbs the unknown contribution of the
first pair into a square. Private paths will remove the colors without
changing the order.

A single comparison therefore reduces to the nonsquare problem.
Adding two interchangeable vertices of a fresh color reverses the
answer to the square test. To understand the power of that test we
must also ask how much adaptive computation can be encoded in a
single comparison of square classes, and how cheaply the entire
square test can be decided.

\subsection{Statements}

Let $\GI$ be the language of isomorphic graph pairs. Our two oracle
classes are
\[
  \LG=\PP^{\GI[O(\log n)]},
  \qquad \TT=\PP^{\GI}_{\mathrm{tt}} .
\]
Here $n$ is the original input length. The first class allows adaptive
decision queries. In the second, a deterministic polynomial-time
machine prepares all queries before seeing any answers and then
computes for polynomial time. All completeness assertions use
polynomial-time many-one reductions. Both classes contain $\PP$ and
are closed under complement. We use explicit encodings throughout.

\begin{thm}[One bit]\label{th:one}
Each of the following languages and its complement is complete for
$\LG$.
\begin{enumerate}
\item The integer $a(X)$ is a $k$th power, for a fixed $k\ge 2$.
\item The residue $\val_p(a(X))\bmod k$ belongs to $S$, for a fixed
prime $p$, a fixed $k\ge 2$ and any nonempty proper subset
$S\subset\ZZ/k\ZZ$.
\item The total number $\Omega(a(X))$ of prime factors, counted with
multiplicity, is odd.
\end{enumerate}
In the first assertion the hard instances all have order $u^k$ or
$2u^k$, with $u$ unspecified.
\end{thm}

For the general theorem write $p_i$ for the $i$th prime, in increasing
order. Put
\[
 R_k(b)=\bigl(\val_{p_i}(b)\bmod k\bigr)_{i\ge1}
 \quad (b\ge1).
\]
This is a finitely supported sequence. A test of this sequence has
the same value on all finite representations obtained by appending
zeroes. We call it \emph{shallow} if for each length $m$ one can
construct in polynomial time in $m+1$ a fan-in-two Boolean circuit
of depth $O(\log(m+2))$ evaluating the test on that length. Residues
use a fixed binary encoding. Negations are allowed. This convention
uses polynomial-time construction.

\begin{thm}[Power classes]\label{th:power}
Fix $k\ge2$.
\begin{enumerate}
\item For any language $L\in\LG$ and any positive integers $b_0,b_1$
there is a polynomial-time map $x\mapsto X$ with
\[
                  a(X)=u^k b_{[x\in L]}
                  \qquad\text{for some integer }u\ge1 .
\]
\item If $F$ is a nonconstant shallow test, the language defined by
$F(R_k(a(X)))=1$ is $\LG$-complete. The two values $b_0,b_1$
in the reduction can be any representatives giving the indicated
answers.
\item There exists a fixed polynomial-time test on the sequence
$R_2$ giving a $\TT$-complete language. Here the test receives the
residue word, with no other input.
\end{enumerate}
\end{thm}

The last clause identifies exactly where the bound on the final
Boolean computation is used. Whether $\LG=\TT$ is immaterial to
the theorem. In particular, its two completeness assertions give no
separation.

\begin{thm}[Simultaneous restrictions]\label{th:join}
Fix a rational $0<\epsilon<1$ and an integer $M\ge2$. All the
reductions in Theorems~\ref{th:one} and~\ref{th:power} can output
graphs on $N$ vertices satisfying
\[
 \operatorname{diam} X=2,\qquad
 \kappa(X)\ge N-N^\epsilon,\qquad
 \tau(X)\equiv -1\pmod M ,
\]
where $\kappa$ is vertex connectivity and $\tau$ counts spanning
trees. The restrictions can also be imposed as part of each total
language.
\end{thm}

The parameters are fixed before the input is received. In particular,
the polynomial for the reduction can depend on $1/\epsilon$. Even
at $M=2$ the spanning-tree condition rules out some otherwise
convenient symmetric constructions.

\subsection{Relation to previous work}

The decision and counting problems for isomorphism are closely
related. Mathon's reduction \cite{mathon} and the account of Booth
and Colbourn \cite{booth} give the starting point for our upper
bounds. Their orbit counts require only parallel queries. Our
additional task is to decide a predicate of all those counts within
a logarithmic adaptive budget.

The closest predecessor of the construction in the other direction
is the Combining Lemma of Beals, Chang, Gasarch and Tor\'an
\cite[Lemma 3.2]{bcgt}. They recover a whole list of isomorphism
answers from one automorphism order. Their construction uses primes
above the input sizes and removes factorial contributions in descending
order. Here the primes can be prescribed in advance, including the
prime two. We arrange all unwanted factors simultaneously into a
$k$th power. This allows a fixed predicate to read the answer without
access to the integer order.

Arvind, Beigel and Lozano \cite{abl} study divisibility of $a(X)$
by a fixed integer. Divisibility by $p$ asks whether $\val_p(a(X))$
is positive. Our periodic test can switch its answer arbitrarily
far along the nonnegative integers. The distinction matters already
in \eqref{eq:first}, since $ab$ may contain a large power of two.
We draw no conclusion here about the hardness of fixed divisibility.

The organization by oracle access follows the study of bounded
queries and optimization \cite{wagner,krentel}. In the present case
positive combinations of isomorphism instances are crucial. We give
the constructions explicitly, in the spirit of the circuit reductions
of Tor\'an \cite{toran,reductions}. For broader context on counting
classes see K\"obler, Sch\"oning and Tor\'an \cite{kst} and Arvind
and Kurur \cite{ak}. Running-time bounds for general isomorphism
such as Babai's \cite{babai}, and the more recent bound proposed by
Hajiaghayi and JafariRaviz \cite{hj}, are independent of the
classification here.

Sections~\ref{sec:queries}--\ref{sec:parallel} prove the first two
theorems. Section~\ref{sec:join} gives an order-preserving graph
construction. Sections~\ref{sec:up}--\ref{sec:gap} explain why an unambiguous
verifier for either side of the square test would give one for
graph nonisomorphism, even with substantial extra information on
certain comparisons. Section~\ref{sec:cyclic} applies the group
recovery argument to graphs with cyclic actions on vertex orbits.

\section{Positive combinations of comparisons}\label{sec:queries}

We describe the encodings carefully because different steps of the
argument require different properties. The composition of Boolean
functions requires preservation of the existence of isomorphisms.
The order construction requires precise control of their number.
The certificate arguments will also use the extension of specified
permutations.

\subsection{Colors and component permutations}

Graphs may temporarily have vertex colors. A comparison always uses
a common palette, and an isomorphism preserves every color. A pin
is a fresh color at one vertex on each side, refining the old color.
Formally the new color records both the old color and the name of
the pin. Thus a proposed correspondence that violates old colors
cannot become feasible after pinning.

\begin{lem}\label{lem:color}
One can replace colored graphs by ordinary connected graphs with
a bijection on every set of isomorphisms in a comparison. On
automorphisms this bijection respects composition. For $s$ vertices
and $c$ available colors the size is $O((s+1)(c+1))$.
\end{lem}
\begin{proof}
Number the colors from $1$ through $c$, using a single numbering for
the comparison. Add two isolated vertices with distinct fresh colors.
At each vertex of color $i$ attach three private paths of lengths
$1,2,3+i$, measured in edges. Their new vertices are disjoint. Delete
the color information. Old vertices, including the two extra ones,
are exactly those of degree at least three. The components left on
removing all old vertices recover the three lengths at each attachment.
The extra two vertices are therefore recognizable, and any permitted
map on the original vertices extends uniquely along the paths.

Finally add a vertex adjacent to every vertex constructed so far.
Before this step the graph had at least two components, so the new
vertex is uniquely universal. Removing it recovers the preceding
construction. The bound follows by summing the path lengths.
\end{proof}

When colors are removed from a single graph the same proof applies
with any faithful numbering of its palette. In particular we may
take a disjoint union of many graphs and refine every color by a
block index. Its automorphism group is then the direct product of
the groups on the blocks. We call this operation a \emph{tagged
union}. Even identical tagged blocks contribute separate factors.
An untagged union of connected copies has a different effect.

\begin{lem}\label{lem:wreath}
Suppose the connected components of $Y$ have distinct isomorphism
types $T_1,\ldots,T_r$ with respective multiplicities $d_1,\ldots,d_r$.
Then
\[
                a(Y)=\prod_{i=1}^r d_i!\,a(T_i)^{d_i}.
\]
The same formula holds with colors retained.
\end{lem}
\begin{proof}
An automorphism induces a permutation of the components of each
type. All such permutations lift by fixing identifications with a
representative. For a given permutation there are $a(T_i)$ choices
of the map on each source component of type $i$. These choices are
independent since the target components are distinct.
\end{proof}

\subsection{Two Boolean operations}

Let $[A,C]$ denote a rooted ordered pair, with first child $A$ and
second child $C$. We also use a rooted unordered pair $\{A,C\}$
with two children, allowing repetition. The brackets in these
expressions denote constructions on graphs. Brackets around a
proposition denote its indicator.

Here is a precise implementation. First turn a leaf into a rooted
graph by adding a leaf root adjacent to all its vertices. Keep the
original vertices of a separate type. For an internal node add a
parent vertex and connect it through one fresh intermediate vertex
to each child root. The intermediate vertices record the two positions
for an ordered pair and have the same color for an unordered pair.
Parent types record the operation. Refine the colors by depth and
mark the top root. Use fresh copies for all occurrences. After
deleting a parent in its descendant graph, the two branches are
connected, each with its own intermediate vertex. Thus isomorphisms
of these objects are exactly the recursively permitted matchings
of the branches. An empty leaf still has its leaf root.

\begin{lem}[Monotone composition]\label{lem:monotone}
Suppose a deterministic polynomial-time construction on an input of
length $n$ produces graph comparisons and a polynomial-size, fan-in-two
monotone circuit of depth $O(\log(n+2))$ on their answer bits. One
can produce in polynomial time a single graph comparison with the
same answer.
\end{lem}
\begin{proof}
If the two bits are $[A\iso B]$ and $[C\iso D]$, conjunction is the
comparison
\[
                        [A,C]\ \iso\ [B,D].
\]
For disjunction compare
\begin{equation}\label{eq:or}
          \{[A,C],[B,D]\}\ \iso\ \{[A,D],[B,C]\}.
\end{equation}
The matching in the displayed order works exactly when $C\iso D$.
The crossing matching works exactly when $A\iso B$. This remains
true if all four objects agree. There are only two bijections of
a two-element set, even when both have the same effect on types.

Use constant yes and no comparisons for constants. Expand recursively
from the output. At any layer a comparison requires at most four
occurrences of lower comparisons, counting duplications liberally.
For depth $h$ and maximum leaf size $s$, the total number of vertices
is $O(4^{h+1}(s+1))$ before color removal. Each occurrence has
polynomial description length, and all colors can be removed together
by Lemma~\ref{lem:color}. Repeatedly removing colors at intermediate
steps would give a much less useful size bound.
\end{proof}

\subsection{Threshold comparisons}

We use the sorting network theorem of Ajtai, Koml\'os and
Szemer\'edi \cite{aks}. In the form needed here it gives
polynomial-time constructible depth $O(\log(m+2))$ networks on
$m$ wires. One can pad to a power of two with zeroes for descending
order. A comparator on bits produces their disjunction and
conjunction. In particular we obtain monotone circuits for every
predicate
\[
                   T_r(z)=\ind{\sum_{i=1}^m z_i\ge r}.
\]
We take $T_r=1$ for $r\le0$ and $T_r=0$ for $r>m$.
All thresholds of a common list may share one sorting network,
although the proof needs only polynomial size. This use of a
\emph{monotone} threshold will be important twice. A small circuit
for binary addition with unrestricted negations would not suffice
for the first application.

\begin{prop}[Logarithmic-depth postprocessing]\label{prop:nc}
The class $\LG$ consists exactly of languages decidable by a
polynomial-time construction of a list of parallel $\GI$ queries
and a polynomial-size Boolean circuit on their answers of fan-in
two and depth $O(\log(n+2))$.
\end{prop}
\begin{proof}
First consider such a circuit on bits $z_1,\ldots,z_m$, with $m$
polynomially bounded in $n$. Compute their weight $w$ by binary
search on $0,\ldots,m$. Each step compares $w$ with one integer
using a threshold circuit and Lemma~\ref{lem:monotone}. This costs
at most $\lceil\log_2(m+1)\rceil$ oracle queries.

Build both polarities of every gate, using De Morgan's laws to move
negations down to the leaves. The circuit size at most doubles
apart from wiring, and depth stays logarithmic. Now replace every
negative literal by
\begin{equation}\label{eq:weight}
                    \neg z_i \quad\longmapsto\quad
                    \ind{\sum_{j\ne i}z_j\ge w}.
\end{equation}
On the actual answer vector the sum on the right is $w-z_i$.
This identity works also for $w=0$ and $w=m$. The replacement
depends on the learned integer $w$, which is now a constant. It
adds only one layer of threshold circuits, of total polynomial size
and logarithmic depth. The whole monotone circuit can be decided by
one final query. An empty query list needs no search.

Conversely, clock an oracle machine for $\LG$ on every hypothetical
answer sequence, with a polynomial time bound and a known bound
$d=O(\log(n+2))$ on the number of queries. We may reject attempts
to exceed either bound and pad terminated runs with ignored queries.
This does not affect the result on the true computation. Construct
the full tree of questions and output bits by simulation. It has
fewer than $2^{d+1}$ nodes. Ask all internal questions in parallel.
At each node select its child value using the bit at that node,
with a constant-depth fan-in-two multiplexer. The resulting circuit
has depth $O(d+1)$, as required.
\end{proof}

A useful feature of the proof is that it controls the query count
in terms of the number of input bits to the circuit. For example
a circuit receiving one bit for each unordered pair of $N$ vertices
needs at most $2\log_2 N+O(1)$ adaptive queries, regardless of its
polynomial size. The exponent in the running time can depend on
the circuit depth constant.

\section{From a transcript to one order}\label{sec:transcript}

The preceding proof selected a path in a binary tree by negating
some answers. For the reduction to an order we want a linear
combination of \emph{positive} comparisons. A change of coordinates
from leaves to nested sets makes this possible.

\subsection{The greatest feasible answer sequence}

Fix the clocked and padded machine in the proof of
Proposition~\ref{prop:nc}. For a particular input put $D=2^d$ and
identify a binary sequence with its value in $0,\ldots,D-1$, reading
the earliest answer as the most significant bit. Let $t$ be the
true sequence. The reduction itself is not given $t$.

Call a sequence $s$ feasible if every bit equal to one designates
a true isomorphism on the path associated to $s$. No condition is
placed on a zero bit. In particular the all-zero sequence is feasible.
Write $E_s$ for the indicator of feasibility. It is the conjunction
of at most $d$ positive comparisons. Define
\begin{equation}\label{eq:threshold}
           B_r=\bigvee_{s=r}^{D-1} E_s
               \quad(0\le r<D),\qquad B_D=0.
\end{equation}

\begin{lem}\label{lem:greatest}
The $B_r$ can all be represented by individual $\GI$ queries
constructed in polynomial time. Their values are $[t\ge r]$.
Consequently for any integers $c_0,\ldots,c_{D-1}$,
\begin{equation}\label{eq:difference}
          \sum_{r=0}^{D-1} c_r(B_r-B_{r+1})=c_t .
\end{equation}
\end{lem}
\begin{proof}
The sequence $t$ is feasible. Any larger $s$ first differs by
asserting a one in a position where $t$ has a zero. The shared
prefix ensures that the question is identical on the two paths,
so $s$ is infeasible. Thus $t$ is the greatest feasible sequence.
This argument permits queries after the first difference to be
entirely unrelated. It proves the value assertion and hence
\eqref{eq:difference}. Balance the conjunctions and disjunctions
in \eqref{eq:threshold}. Their combined depth is at most
$\lceil\log_2(d+1)\rceil+d+O(1)$. Apply Lemma~\ref{lem:monotone}
separately for each of the polynomially many $r$.
\end{proof}

\begin{example}
Suppose $x$ is the first answer and $y,z$ are the answers to the
two possible second questions on the zero and one branches.
For leaves $00,01,10,11$ the feasibility values are $1,y,x,xz$.
The threshold values and the indicator of accepting just $01,10$
are
\[
 (B_0,B_1,B_2,B_3,B_4)=(1,x\vee y,x,xz,0),
 \qquad B_1-B_3 .
\]
If $x=1$, the answer no longer depends on $y$. Thus the method
allows a true comparison on a path which was never taken.
\end{example}

\subsection{A factor with one controlled prime}

Fix $k\ge2$. For any prime $p$ and any comparison of connected
graphs $A,B$, put
\[
  a=a(A),\quad b=a(B),\quad \delta=[A\iso B],
  \qquad H=(p-1)!\,a^{p-1}b.
\]
\begin{lem}[Cancellation]\label{lem:factor}
There is a graph with order $H^k p^\delta$, constructible in
time polynomial in $p,k,|A|+|B|$. The construction has no need
to evaluate $H$. Here and below $|A|$ denotes the vertex count.
\end{lem}
\begin{proof}
Form one block consisting of $p-1$ interchangeable copies of $A$
and one copy of $B$, with no distinguishing marks. If $A\not\iso B$
the block contributes $H$ by Lemma~\ref{lem:wreath}. If $A\iso B$
all $p$ components can be permuted, so its order is $p!\,a^p=pH$.
In each of $k-1$ further blocks distinguish the $B$ component by
color, even when $A\iso B$. These each have order $H$. Give every
block its own tag and take their union. Removing colors preserves
the product $H^k p^\delta$ by Lemma~\ref{lem:color}. Before color
removal there are $k((p-1)|A|+|B|)$ vertices.
\end{proof}

The ratio of the two permutation factors is $p!/(p-1)!=p$, with no
other prime. Since the entire baseline $H$ appears $k$ times, even
a prime occurring in $a$ or $b$ is available for the extra factor.
This explains the difference from choosing markers that exceed the
input sizes \cite{bcgt}.

\begin{prop}[Nonnegative sums]\label{prop:sums}
Given a list of comparisons with truth values $\delta_j$, primes
$q_j$ and nonnegative integers $h_j$, one can realize
\[
                       U^k\prod_j q_j^{h_j\delta_j}
\]
as an automorphism order. The time and size are polynomial in the
total input length for $q_j,h_j,k$ given in unary.
\end{prop}
\begin{proof}
Connect and encode each comparison once using Lemma~\ref{lem:color}.
For each $j$ take $h_j$ separately tagged copies of the construction
of Lemma~\ref{lem:factor}. A final tagged union followed by color
removal gives the product, with $U$ equal to the product of the
baselines with multiplicity. For an empty product take a rigid
graph. There is only a constant number of color removals after
the initial comparisons, so the size is polynomial.
\end{proof}

\subsection{Prescribing the representative}

Multiplicities in a union must be nonnegative. For equalities modulo
$k$ one can replace $-1$ by $k-1$. There is a small extra point
when an exact representative $b$ is requested, since having the
right residues alone would allow a fractional $k$th root of the
ratio. We keep track of the multiples added.

\begin{thm}[Choice from a list]\label{th:list}
Suppose that for each leaf $s$ of the logarithmic-query machine a
positive integer $b_s$ is specified as a list of primes with
multiplicity. Assume the whole array can be constructed in
polynomial time with all primes in unary. One can construct a graph
$X$ in polynomial time such that
\[
                          a(X)=U^k b_t
\]
for an integer $U\ge1$, where $t$ is the true transcript. The
assertion holds also for input-dependent $k\ge2$ given in unary.
\end{thm}
\begin{proof}
For each occurrence of a prime $p$ in the list for leaf $s$, take
one factor of Lemma~\ref{lem:factor} with comparison $B_s$ and
$k-1$ factors with comparison $B_{s+1}$, all at the same prime.
The exponent beyond the baseline powers for this occurrence is
\[
        B_s+(k-1)B_{s+1}=[s=t]+kB_{s+1}.
\]
The second summand is a nonnegative multiple of $k$. The first
summands, multiplied as powers of their indicated primes, give
exactly $b_t$. Proposition~\ref{prop:sums} combines all occurrences.
The polynomial bounds follow from the assumed list size and
Lemma~\ref{lem:greatest}.
\end{proof}

For example, a ternary choice $1,12,25$ can be read at the two
primes $3,5$ modulo three, while keeping the factor $2^2$ in the
second representative. The true representative may contain prime
powers of exponent at least $k$. The construction retains them.
Only recovery of the chosen leaf from the residues requires distinct
residue vectors.

\begin{cor}\label{cor:lower}
For every $L\in\LG$ and positive constants $b_0,b_1$, the first
claim of Theorem~\ref{th:power} holds. Every nonconstant predicate
of $R_k$ gives an $\LG$-hard test on graph orders.
\end{cor}
\begin{proof}
Label a leaf by $b_1$ if its simulated output accepts and by $b_0$
otherwise. The two lists are fixed. For the second conclusion
choose two finite words with opposite answers, and take the
products of their prime powers as representatives. Every word
is realizable since the prime exponents can be prescribed
independently. Multiplication by $U^k$ preserves the answers.
\end{proof}

There is no computability assumption on the predicate in this
hardness argument. The two words can be hardwired in a reduction
for a fixed predicate. An upper bound needs an actual method for
evaluating it, which we give next.

\section{Reading the order with few queries}\label{sec:upper}

\subsection{The orbit table}

Number the vertices of $X$ from $1$ to $N$. Write $G_i$ for the
pointwise stabilizer of $1,\ldots,i$ in $G_0=\Aut X$. Let
\begin{equation}\label{eq:row}
 S_i=G_{i-1}i,\qquad
 z_{ij}=[j\in S_i]\quad (i\le j\le N),\qquad
 s_i=\sum_{j=i}^N z_{ij}.
\end{equation}
Every $z_{ij}$ comes from one comparison of two copies of $X$.
Pin the first $i-1$ vertices identically, then match $i$ to $j$
by one further pin. These queries need no knowledge of previous
rows. The stabilizer of $i$ inside $G_{i-1}$ is $G_i$. Hence
\begin{equation}\label{eq:product}
      a(X)=\prod_{i=1}^N [G_{i-1}:G_i]=\prod_{i=1}^N s_i .
\end{equation}
Here $G_N=1$. This is the counting reduction
\cite{mathon,booth}. In particular $1\le s_i\le N-i+1$,
and $a(X)$ divides $N!$ by the faithful vertex action. We use the
empty product for the empty graph.

\begin{lem}\label{lem:res}
For fixed $k$, the residues of the exponents of all primes at most
$N$ in $a(X)$ are simultaneous outputs of a polynomial-time
constructible Boolean circuit of polynomial size and depth
$O(\log(N+2))$ on the bits in \eqref{eq:row}.
\end{lem}
\begin{proof}
For row $i$, sort the bits by the networks of \cite{aks}. The
conjunction of the $j$th threshold and the negation of the next is
$[s_i=j]$. For each prime $p\le N$, select from a precomputed
table the bits of $\val_p(j)\bmod k$ using these indicators. Each
output bit is a balanced disjunction over the positive $j$ for
which that bit is one. Values on all-zero rows can be assigned
arbitrarily since $z_{ii}=1$.

For each prime separately, add its row values by a balanced tree
of additions in $\ZZ/k\ZZ$. Each addition is a constant-size
Boolean operation for fixed $k$. By \eqref{eq:product} the output
is the required residue. All prime lists and small tables can be
prepared by elementary division on integers at most $N$. All the
prime circuits run in parallel.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:one} and the second part of
Theorem~\ref{th:power}]
Append the shallow test to the circuit of Lemma~\ref{lem:res}.
Primes greater than $N$ have exponent zero, so trailing-zero
invariance makes the result correct. Proposition~\ref{prop:nc} gives
membership in $\LG$, using at most
\[
                  \left\lceil\log_2\left(1+\binom{N+1}{2}\right)
                  \right\rceil+1
\]
queries. Apply Corollary~\ref{cor:lower} for hardness.

Perfect powers correspond to the all-zero word, tested by a balanced
conjunction. For a residue condition on one prime use its designated
coordinate or zero if absent. The parity of $\Omega$ is the exclusive
or of the coordinates for $k=2$, again a balanced tree. Nonconstancy
in each case follows by evaluating on prime powers. The same reasoning
applies to the complementary predicates, or one may reduce the
complement of each source language. For perfect powers choose
$b_1=1$ and $b_0=2$ to obtain the asserted promise.
\end{proof}

\subsection{Exact exponents and variable powers}

A minor modification gives exact exponents with the same depth.
This has a consequence for power tests in which the exponent is
part of the input. We include a direct argument to avoid any need
to factor an integer supplied by the user of a decision procedure.

\begin{prop}\label{prop:exact}
The vector of exact prime exponents of $a(X)$ for $p\le N$ can be
computed from the orbit bits by a polynomial-size logarithmic-depth
Boolean circuit, constructible in polynomial time. Testing whether
$a(X)$ is a $k$th power with $k\ge2$ specified in binary is
$\LG$-complete. Testing whether it is a $k$th power for some
$k\ge2$ is also $\LG$-complete.
\end{prop}
\begin{proof}
For each prime $p$ and each row $i$ use an indicator for every
event $\val_p(s_i)\ge j$ with $1\le j\le\lfloor\log_2 N\rfloor$.
Each indicator is a balanced disjunction of exact row-size tests.
The weight of these indicators for fixed $p$ is $\val_p(a(X))$.
Sort them and decode the unique value by adjacent thresholds.
This adds only a constant number of logarithmic-depth stages.
For $N<2$ all tests can be decided directly.

The exponent of $p$ in $N!$ is
$\sum_{h\ge1}\lfloor N/p^h\rfloor<N$ for $N\ge2$.
Thus all possible values lie in $[0,N]$. Even with $k$ in binary
the preprocessing can tabulate which of these small values are
multiples of $k$. Check all primes in parallel and conjoin the
answers. For the existential variant take a disjunction over
$2\le k\le N$. If $a(X)>1$, any possible $k$ divides a positive
exponent and is bounded by $N$. The order one is a power for
every such $k$. Proposition~\ref{prop:nc} proves the upper bounds.

Fixed $k=2$ suffices for hardness of the input-exponent version.
For the existential test, a nonsquare of the form $2u^2$ might
be a cube. Even using a large fixed even exponent in Theorem~\ref{th:list}
would leave open the possibility of an odd power of coprime
exponent. We remove that possibility by adjoining a separate
prime of controlled exact valuation, as follows.

First produce a graph $Y$ of order $u^2$ or $2u^2$, in the intended
orientation. Choose a prime $q>|Y|+2$ of polynomial size, for
example by searching up to $2(|Y|+2)$ using Bertrand's postulate
\cite{erdos}. Adjoin two separately tagged sets of $q$
interchangeable vertices, each contributing $q!$. The resulting
order after color removal is $a(Y)(q!)^2$. Since $q$ cannot divide
$a(Y)$, its exponent in the new order is exactly two. Every
admissible power exponent therefore divides two, and the square
test is unchanged.
\end{proof}

As a further consequence, any fixed predicate with shallow evaluation
on the binary expansion of the order lies in $\LG$ for graph inputs.
Indeed the row sizes can be encoded in binary by exact-value tests.
The uniform threshold circuits for iterated multiplication of Hesse,
Allender and Barrington \cite{hab} multiply them in constant
threshold depth. Replacing each majority gate by a logarithmic-depth
Boolean network and using $O(N\log(N+2))$ output bits gives the
required depth. Use leading-zero invariant predicates or select
the correct length in parallel. The hardness argument for power
classes need not apply to a predicate of the binary expansion.

\subsection{Examples of shallow tests}

A convenient family uses a fixed finite abelian group $A$ and weights
$w_i\in A$ computable in polynomial time in $i$ given in unary. Let
$k$ annihilate $A$. The value
\[
              f(b)=\sum_i \val_{p_i}(b)w_i
\]
depends only on $R_k(b)$. Membership of $f(b)$ in a fixed subset
$T\subset A$ is shallow by a tree of additions in $A$. It gives a
complete language precisely in the nonconstant case, since a
constant language cannot be hard for a class containing nonconstant
languages. The criterion for nonconstancy is that $T$ meet but
not contain the subgroup generated by the weights. Indeed inverses
of weights are nonnegative multiples in a finite group.

For a nonlinear example count the coordinates of $R_k(b)$ that are
nonzero and ask whether the count is a positive square. Thresholds
followed by a disjunction over the permitted counts give a shallow
test. It distinguishes $1$ from a prime. For $k=2$ this counts
primes in the squarefree part. It can ignore the sizes of all these
primes and still give a complete language.

One may also ask whether $b$ is simultaneously a square and a cube,
or whether it is exactly one of the two. Both tests use $k=6$.
The first asks whether every coordinate is zero. The second takes
the exclusive or of two universal conditions, divisibility by two
and by three of every exponent. The representatives $1$ and $4$
distinguish the two answers for the exclusive or. This illustrates
why it is useful to allow arbitrary pairs of representatives.

\section{A single order for parallel queries}\label{sec:parallel}

A list of comparisons has a vector of answers. We now prescribe
that whole vector at consecutive primes. The resulting statement
concerns a function of the order before any Boolean decision is
made. The distinction is useful because a fixed predicate may
itself implement arbitrary polynomial-time postprocessing.

\begin{lem}[Simultaneous residues]\label{lem:vector}
For a list of $m$ graph comparisons with answers $x_i$, a
polynomial-time construction gives a graph $Z$ with
\[
                  a(Z)=U^k\prod_{i=1}^m p_i^{x_i}.
\]
In particular the first $m$ residues are $x_i$ and every later
residue is zero. Any positions in the list may instead contain
specified constants in $\{0,\ldots,k-1\}$.
\end{lem}
\begin{proof}
The primes $p_i$ have size $O(i\log(i+1))$ by the classical bounds
on the $i$th prime, for example \cite{axler}. They can be
generated up to $p_m$ by trial division in polynomial time.
Apply Proposition~\ref{prop:sums} with one occurrence per comparison.
Use as many constant true comparisons at a position as its
specified constant. Every baseline contribution vanishes modulo
$k$, including all contributions at primes after $p_m$.
\end{proof}

For a concrete illustration take three pairs of graphs with answers
$x,y,z$. At $k=2$ the squarefree part of the order constructed above
is $2^x3^y5^z$. Even if one component has an automorphism group of
order divisible by $30$, the three answers can be read independently.
By comparison, the method in \cite[Lemma 3.2]{bcgt} extracts its
answers successively from the full order.

\begin{proof}[Proof of Theorem~\ref{th:power}, part 3]
Fix a binary encoding of a Boolean circuit with a designated output
and an ordered list of input ports. A description $c$ of length
$\ell$ and an assignment $z$ of exactly the required length have
the representation
\begin{equation}\label{eq:word}
                          1^\ell 0\,c\,z\,1 .
\end{equation}
Define a predicate $F_*$ by first dropping trailing zeroes, then
checking this format and evaluating the circuit on $z$. Reject
the empty word, ill-formed descriptions, cyclic circuits and
length mismatches. The terminal one ensures that even an assignment
ending in a long string of zeroes is recovered. This defines a
fixed polynomial-time, trailing-zero invariant predicate.

For $L\in\TT$, prepare the parallel queries on input $x$. With $x$
fixed, the postprocessing is a polynomial-time Boolean computation
on the answer vector. A polynomial-size circuit $c_x$ for it is
constructible in polynomial time. Explicitly, bound the tape area
and time by a polynomial and write a layer of local transition gates
for each step of a single-tape simulation, including a head and state
indicator at each cell. The initial layer contains the fixed input
and the answer ports. Hold the output fixed after termination and
reject computations running beyond the clock. This constructs the
desired circuit even on hypothetical answer vectors.

Use Lemma~\ref{lem:vector} at $k=2$ to realize the positions of
\eqref{eq:word}, with the bits of $c_x$ fixed and the positions
for $z$ occupied by the queries. The resulting graph is accepted
exactly when $x\in L$. Conversely use the parallel orbit comparisons
in \eqref{eq:row}, compute the residue vector and apply $F_*$
deterministically. This gives membership in $\TT$.
\end{proof}

\begin{cor}
Let $\mathcal F$ be the family of languages of graphs specified by
polynomial-time tests of $R_2(a(X))$. Then $\LG=\TT$ if and only
if every language in $\mathcal F$ belongs to $\LG$.
\end{cor}
\begin{proof}
Every such test lies in $\TT$ by the orbit comparisons. The converse
uses $F_*$ and closure under many-one reductions. Also $\LG\subseteq
\TT$ by Proposition~\ref{prop:nc}.
\end{proof}

The cost of the test in this statement is measured on the explicit
word of residues, which we can truncate after the primes at most
$N$. A binary encoding of a large sparse integer can be much shorter
than a word indexed by all primes through its largest prime divisor.
No assumption about fast arithmetic on such an encoding is needed.

\section{Connectivity and spanning trees}\label{sec:join}

We prove a more flexible form of Theorem~\ref{th:join}. A join of
graphs on disjoint vertex sets adds every possible edge between
different sets. We will use many parts. Complementation then makes
them components, so symmetry can be controlled before the join.
The Laplacian controls their contribution to the tree count.

\begin{thm}[Prescribed tree residue]\label{th:resjoin}
Fix $M\ge2$, an integer $b$ and a rational $0<\epsilon<1$. Every
graph $X$ can be transformed in polynomial time into a graph $Z$
with $\Aut Z\cong\Aut X$ and
\[
  \operatorname{diam}Z=2,\quad \kappa(Z)\ge N-N^\epsilon,
  \quad N\equiv-1\pmod M,\quad \tau(Z)\equiv b\pmod M ,
\]
where $N=|Z|$.
\end{thm}

\subsection{The contribution of one part}

For a graph $H$ let $C(H)$ denote the result of attaching one
private leaf to every vertex. Assume $H$ has no isolated vertices.
The leaves of $C(H)$ are then recognizable by degree. Every
isomorphism of cores extends uniquely, and every isomorphism of
the enlarged graphs restricts to one on the cores. The complement
of $C(H)$ is connected for $|H|\ge2$, since the leaves form a
clique there and every old vertex is adjacent to a leaf there.

Write $L_Y$ for the degree matrix minus the adjacency matrix of
$Y$. Put
\[
        P_Y(x)=\frac{\det(xI+L_Y)}{x}.
\]
This is an integral polynomial since the constant vector is in the
kernel. We will substitute residues even at $x=0$. The matrix-tree
theorem gives $P_Y(0)=|Y|\tau(Y)$, also when $Y$ is disconnected.
Indeed the coefficient of $x$ is the sum of all principal cofactors.
For a proof of the cofactor formula see \cite{chaiken}.

\begin{lem}\label{lem:corona}
For $H$ on $s$ vertices,
\[
                 P_{C(H)}(-1)=(-1)^{s+1}.
\]
\end{lem}
\begin{proof}
Order the old vertices first and the new leaves second. Then
\[
        L_{C(H)}-I=
            \begin{pmatrix}L_H&-I\\-I&0\end{pmatrix}.
\]
Swapping the two blocks of $s$ columns has sign $(-1)^{s^2}$.
The resulting matrix is block upper triangular of determinant one.
Division by the argument $-1$ gives the stated sign.
\end{proof}

This identity eliminates the internal edges of $H$ from the
congruence. It remains valid for a disconnected $H$. Only the
automorphism argument uses absence of isolates.

\begin{lem}[Join formula]\label{lem:join}
Let $Z$ be the join of $r\ge2$ nonempty graphs $Y_i$ of sizes
$n_i$, with $N=\sum n_i$. Then
\begin{equation}\label{eq:join}
            \tau(Z)=N^{r-2}\prod_{i=1}^{r}P_{Y_i}(N-n_i).
\end{equation}
\end{lem}
\begin{proof}
Over the reals split the space of vertex functions as the direct
sum of the subspace of partwise constants and the spaces supported
on a single part with sum zero there. On the latter space for part
$i$, the Laplacian is the restriction of $L_{Y_i}+(N-n_i)I$.
The determinant on that space is $P_{Y_i}(N-n_i)$, since we have
removed one constant eigenvector. Further zero eigenvalues of
$L_{Y_i}$, if any, still contribute after shifting.

On partwise constants with values $c_i$ the new values are
$Nc_i-\sum_j n_jc_j$. There is one zero eigenvalue and $r-1$
eigenvalues $N$. The product of all nonzero eigenvalues is
$N\tau(Z)$ by the cofactor identity. Cancelling $N$ in the integers
gives \eqref{eq:join}.
\end{proof}

\begin{prop}\label{prop:mod}
Take $t\ge1$ graphs $H_i$ whose sizes are multiples of $2M$ and
one graph $J$ of size $-1$ modulo $M$. For the join $Z$ of the
$t$ graphs $C(H_i)$ and $J$, one has
\[
                         \tau(Z)\equiv\tau(J)\pmod M .
\]
\end{prop}
\begin{proof}
Each doubled part has size zero modulo $M$, so $N\equiv-1$.
The factor $N^{t-1}$ contributes $(-1)^{t-1}$. Each doubled
part contributes $-1$ by Lemma~\ref{lem:corona}, and the last
part contributes
\[
             P_J(0)=|J|\tau(J)\equiv-\tau(J)\pmod M .
\]
The product of the signs is $(-1)^{t-1+t+1}=1$. All substitutions
are into integral polynomials. In particular no division by a
nonunit modulo $M$ has occurred.
\end{proof}

\subsection{Rigid parts of controlled size}

Choose a cycle of length $c\ge5$ with $c\equiv b\bmod M$. At two
adjacent vertices attach pendant paths of distinct positive lengths
$1$ and $h$ with $h\ge2$ chosen so that $c+1+h\equiv-1\bmod M$.
Call the graph $J$. Its unique cycle is intrinsic, and fixing the
two distinguished adjacent vertices individually fixes that cycle
pointwise. The paths have no remaining freedom. Thus $J$ is rigid.
All pendant edges are bridges and a spanning tree omits exactly
one cycle edge. Consequently $\tau(J)=c$. Its complement is
connected because the leaf at the end of the longer path is adjacent
there to every other vertex except its neighbor in $J$, and that
neighbor has a nonneighbor on the cycle. This part has constant
size depending only on the parameters.

We need many pairwise distinguishable rigid cores. The following
explicit supply will also be useful for a quantitative promise in
Section~\ref{sec:gap}.

\begin{lem}\label{lem:labels}
For $T\ge1$ one can construct $T$ pairwise nonisomorphic rigid
trees of the same size $s=O_M(\log(T+2))$, where $2M\mid s$.
One can require $s$ to exceed a given lower bound $l$ at a cost
of $O(l)$ further vertices per tree. Construction time is polynomial
in $T+l+1$ for fixed $M$.
\end{lem}
\begin{proof}
Put $h=\lceil\log_2(T+1)\rceil$. Start with a spine
$v_1,\ldots,v_L$, where $L\ge 2h+5$. Attach one leaf to each
endpoint and one to $v_{L-1}$. Leave $v_2$ unadorned. Use the $h$
pairs of consecutive positions from $v_3$ through $v_{2h+2}$ to
write a binary word of length $h$, attaching one leaf per pair,
at the first or second position as dictated by the bit. Take
distinct words for distinct trees.

The nonleaves induce the spine. Its direction is forced by the
asymmetry between $v_2$ and $v_{L-1}$. Each spine vertex has at
most one leaf attached, so the tree is rigid and its word can be
recovered. Its size is $L+3+h$. Increase $L$ until this exceeds
$l$ and is a multiple of $2M$. The inserted blank positions do
not affect the direction or the encoding.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:resjoin}]
Use Lemma~\ref{lem:color} with one original color to obtain a
connected core $D$ with at least two vertices and the required
automorphism group. Adjoin to $D$ as a disjoint component a rigid
tree with one branch point and arms of lengths $1,2,a$ for $a>2$.
Choose the tree size $a+4$ larger than $|D|+|J|$ and so that
the total size $m$ of the resulting core $H$ is a multiple of $2M$.
Every sufficiently large size occurs, so we can take
$m=O_M(|D|+|J|+1)$. The two components have different sizes,
and $H$ has no isolates.

Take $T=m^d$ for a fixed integer $d>1/\epsilon$.
Use Lemma~\ref{lem:labels} for $T$ further cores of size exceeding
$|J|$. These cores are trees, whereas $H$ is disconnected. Apply
$C$ to all $T+1$ cores and join the resulting parts and $J$.
In the complement the parts are connected. They are pairwise
nonisomorphic by leaf recovery, the distinct words, and the size
of $J$. Every automorphism therefore fixes every part setwise,
and restriction to $D$ identifies the group with $\Aut X$.
Proposition~\ref{prop:mod} proves the two congruences.

Let $B$ be the largest part size. We have $N\ge m^d$ and
$B=O_{M,d}(m+\log m)$. Thus $B\le N^\epsilon$ for large $m$.
For an effective convention simply increase the size of the rigid
tree in $H$ in increments of $2M$ until $B\le N^\epsilon$,
testing by integer powers. The inequality holds for all $m$ beyond
a constant depending only on the parameters, so the extra iterations
are bounded independently of $X$. All sizes are polynomial.

Every two vertices in the same part have a common neighbor outside
it. Different parts are completely joined and a doubled part contains
a nonedge. Hence the diameter is two. Deleting fewer than $N-B$
vertices leaves more than $B$ vertices, necessarily meeting at least
two parts and inducing a connected graph. This proves the bound on
$\kappa$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:join}]
Take $b=-1$ and postcompose each reduction with
Theorem~\ref{th:resjoin}. The exact integer order is unchanged.
Membership for the restricted total languages requires checking the
restrictions. Distances and vertex connectivity are polynomial-time
computable, the latter by splitting vertices into capacity-one arcs
and finding minimum cuts for nonadjacent pairs \cite{ff}. For the
tree count use an integer Laplacian cofactor. Its bit length and
those of all minors are polynomial by the determinant bound from
row norms, so exact elimination with reduced rational entries takes
polynomial time. The remaining predicate is the original language.
\end{proof}

\begin{remark}
In the construction nearly all pairs can be forced adjacent,
yet the full permutation group on the distinguished part is retained.
In a different direction, the simpler choice of just one doubled
core and one rigid part of comparable size suffices for a linear
connectivity bound. The many small rigid parts are what allow
an arbitrary fixed positive exponent in the deficiency.
\end{remark}

\section{Unambiguous answers}\label{sec:up}

An unambiguous verifier for a language accepts exactly one polynomially
bounded certificate on each yes input and none on each no input.
The resulting class is $\UP$ \cite{valiant}. For a promise problem
the same requirements apply only on the promise. We use canonical
binary encodings for all lists of data, including lengths, rejecting
superfluous bits. A fixed order for subquestions is essential when
the number of complete certificates is counted.

\begin{thm}\label{th:up}
For any $\LG$-complete language $L$ in this paper the following
are equivalent.
\begin{enumerate}
\item $\GI\in\co\UP$.
\item $\GI\in\UP\cap\co\UP$.
\item $L\in\UP$.
\item $L\in\co\UP$.
\item $\PP^{\GI}\subseteq\UP\cap\co\UP$.
\end{enumerate}
The same conclusions hold for a $\TT$-complete language.
\end{thm}
\begin{proof}
Assume the first condition. For isomorphic graphs $A,B$, seek the
lexicographically least isomorphism, using the input vertex orders
and the sequence of images of the source vertices. Verify a proposed
map $\pi$ directly. For each position $i$ and each unused image
$j<\pi(i)$ ask whether the prefix
\[
       1\mapsto\pi(1),\ \ldots,\ i-1\mapsto\pi(i-1),\
       i\mapsto j
\]
extends to an isomorphism. This is a pinned comparison, transformed
to ordinary graphs by Lemma~\ref{lem:color}. Require the unique
negative certificate on every such comparison. A nonleast map
fails at the first difference from a smaller one. The least map
passes, and its certificates are individually unique. The number
of comparisons is quadratic at most. This proves the second condition.

Given unambiguous verifiers for both answers, simulate any deterministic
polynomial-time $\GI$ oracle machine by guessing the successive
answers and their certificates. At the first incorrect answer the
corresponding verifier must reject. On the true transcript every
certificate is unique. Testing the output in either orientation
proves the fifth condition, which implies the third and fourth.

Finally both $\GI$ and its complement lie in $\LG\subseteq\TT$.
If $L\in\UP$, reduce the complement of $\GI$ to $L$. If
$L\in\co\UP$, reduce $\GI$ itself to $L$. In either case we obtain
the first condition by closure under deterministic many-one
reductions.
\end{proof}

\begin{cor}\label{cor:np}
For these same languages, $L\in\NP$ and $L\in\co\NP$ are each
equivalent to $\GI\in\co\NP$. Also $L\in\PP$ is equivalent to
$\GI\in\PP$.
\end{cor}
\begin{proof}
An isomorphism supplies an ordinary positive certificate. If the
negative side also has polynomial certificates, the transcript
argument works for both orientations without uniqueness. The
converses use the same two reductions as in Theorem~\ref{th:up}.
Deterministic simulation proves the final statement.
\end{proof}

On the promise $u^k$ versus $2u^k$ either orientation of the
unambiguous question still has exactly the strength of
$\GI\in\co\UP$. Indeed Theorem~\ref{th:list} can put all members
of the complement of $\GI$ on either specified side while respecting
the promise on every input. Conversely, exact orbit comparisons
compute the order with ordinary polynomial access to $\GI$.
This reasoning allows any two distinguishable fixed power classes.
It does not assert an unambiguous upper bound unconditionally.

\subsection{Verifying one table using limited information}

A single integer, the order, exists uniquely on every instance.
This fact does not supply a unique witness for its correctness.
We now determine what can be done if a small amount of correct
instance-specific information is actually supplied.

For a permutation group $G$ on $\{1,\dots,N\}$ let $G_i$ and
$S_i$ have the meanings of \eqref{eq:row}, starting with $G_0=G$.
The following observation applies to every coset $\pi G$ of maps,
including the set of isomorphisms from one graph to another when
nonempty.

\begin{lem}\label{lem:least}
A map $\pi$ is least in $\pi G$ precisely when
\begin{equation}\label{eq:min}
                 \pi(i)=\min\{\pi(j):j\in S_i\}
                    \qquad (1\le i\le N).
\end{equation}
For a prefix fixed through position $l$, the same test at $i>l$
characterizes the least extension in the coset of maps agreeing
with that prefix.
\end{lem}
\begin{proof}
The maps agreeing with $\pi$ through position $i-1$ are exactly
$\pi G_{i-1}$, whose values at $i$ form $\pi(S_i)$. Each smaller
value is therefore attainable by a map agreeing on all predecessors.
The first difference characterization of lexicographic order gives
both conclusions.
\end{proof}

For each $i$ list $S_i$ in increasing order, and for each $j\in S_i$
list the least element of $G_{i-1}$ mapping $i$ to $j$. We call
this the canonical table relative to the given vertex order. Each
row has at most $N$ entries and there are $N$ rows. Together these
permutations generate $G$. Indeed one representative for each image
of $i$ gives a transversal for $G_i$ in $G_{i-1}$. Multiplying by
the inverse of the representative on the left reduces a permutation
to the next stabilizer.

\begin{prop}[Exact order promise]\label{prop:order}
Given the correct order of $\Aut A$ on the source graph alone,
isomorphism of $A,B$ has a polynomial-time unambiguous verifier
on the promise.
\end{prop}
\begin{proof}
Guess the table for the source. Check sorted nonempty rows of
distinct images, verify all recorded permutations directly as
automorphisms with the required pins, and check that the product of
row lengths equals the promised order. Each row is contained in
the true orbit. By \eqref{eq:product} the product equality forces
every inclusion to be equality.

For the permutation recorded at row $i$, verify \eqref{eq:min}
at all positions greater than $i$ to ensure the least extension.
The table is now unique. Guess an isomorphism, check it, and
require \eqref{eq:min} at every position for this map. Exactly
one complete certificate survives if the graphs are isomorphic.
\end{proof}

\subsection{A divisibility antichain}

We use the standard polynomial-time operations on permutation groups
given by generators, including orbit and point stabilizer computation,
membership and group order \cite{fhl,seress}. All groups in this
discussion act on an explicit vertex set.

\begin{thm}\label{th:antichain}
Suppose a polynomial-time membership test specifies a set
$D$ of positive integers in which no two distinct elements divide
one another. Under the promise $a(A)\in D$, positive isomorphism
of $A,B$ has an unambiguous polynomial-time verifier. The set may
depend on the instance, with a uniform polynomial bound for the
membership test.
\end{thm}
\begin{proof}
Guess the source table and verify the permutations as in
Proposition~\ref{prop:order}. Let $H$ be the subgroup they generate.
Compute $|H|$ and require $|H|\in D$. Each permutation is an
automorphism, so $|H|\mid a(A)$. The promise and the antichain
property imply equality. Check all rows against the exact stabilizer
orbits of $H$ and use Lemma~\ref{lem:least} to check every selected
representative. Finally verify the least isomorphism.

For existence, the canonical table generates the whole source group
and meets the order condition. For uniqueness, any passing table
already generates that same group. Its rows and representatives are
then forced, as is the final map.
\end{proof}

One example of $D$ is the interval of integers $[b,2b)$ for any
positive integer $b$. A second is the set of divisors of $N!$ with
a specified value of $\Omega$. Proper divisibility increases
$\Omega$ strictly. Membership is easy by dividing by primes at
most $N$ and checking the factorial exponents, rejecting any
leftover factor. Thus the single number $\Omega(a(A))$ on the
source suffices. It has $O(\log(N+2))$ bits since
$\Omega(a(A))\le\log_2(N!)$. The value depends on the particular
graph and cannot be treated as advice depending only on length.

\begin{cor}\label{cor:omega}
The condition $\GI\in\co\UP$ is equivalent to the existence of a
polynomial-time predicate having on every graph $A$ exactly one
accepting pair $(s,w)$ of polynomially bounded length, with
$s=\Omega(a(A))$.
\end{cor}
\begin{proof}
Assume the condition. Theorem~\ref{th:up} supplies unique
certificates for the orbit comparisons. From the answers compute
$s$ by adding the prime counts of the row sizes. Require $w$ to
be the uniquely ordered transcript including all certificates, and
check the output $s$.

Conversely, given an arbitrary pair of graphs take the untagged
union of their connected encodings from Lemma~\ref{lem:color}.
Guess the unique pair for the union, then verify the canonical
table using the second antichain above. These checks give a unique
table independently of whether the original graphs are isomorphic.
An automorphism exchanging the components exists exactly in
the isomorphic case. If every table entry preserves each component,
so does every element of the generated group. Thus testing the
entries decides which answer holds, with a unique certificate even
on the negative side.
\end{proof}

The parity of the short integer in Corollary~\ref{cor:omega} is
already complete by Theorem~\ref{th:one}. The corollary concerns
unambiguous certification of the integer itself. Verification of a
subgroup generated by a displayed list and certification that it
is the full group are logically separate. For a different approach
to the latter task through polynomial identities see Drecun
\cite{drecun}.

\section{Two pins and exact symmetry information}\label{sec:pins}

Consider a promise problem whose inputs are two colored graphs
together with generating sets for their exact automorphism groups.
The orders of the two groups must be equal. Ask whether the graphs
are isomorphic. In a weaker input format, only the correct common
order is supplied. A reduction to either promise is called
\emph{smart} if, given correct answers so far, it always submits a
promised question. Off the promise the oracle is unrestricted.

Both versions have unambiguous positive certificates by
Proposition~\ref{prop:order} and the group order algorithm. We
will show that the missing negative certificates have the full
strength of unambiguous graph nonisomorphism. The reduction uses
the two-pin argument of Allender, Grochow, van Melkebeek, Moore
and Morgan \cite[Section 3]{allender} for finding a first
nonidentity automorphism. We continue through the stabilizer chain
even when a stabilizer is nontrivial. Compare also the group
recovery procedure of Arvind and Kurur \cite{ak}.

\begin{thm}\label{th:pins}
There is a smart polynomial-time Turing reduction computing
generators of the entire graph automorphism group to the
supplied-group problem, and also to its common-order version.
There are smart decision reductions from $\GI$ to both.
\end{thm}
\begin{proof}
Fix $X$ with ordered vertices. Retain any input colors, and use
the groups $G_i$ in \eqref{eq:row}. Start at $G_N=1$ and suppose
generators of $G_i$ have already been computed. We want one
representative in $G_{i-1}$ for each possible image of $i$.
The image $i$ itself needs only the identity.

Fix $y>i$. If a map in $G_{i-1}$ sends $i$ to $y$, its preimage
$z$ of $i$ must also be greater than $i$. It is possible that
$z=y$. For each candidate $z>i$, pin $1,\ldots,i-1$ identically
in two copies of $X$ and apply two further matched pins as follows.
\[
\begin{array}{c|cc}
      &\text{first pin}&\text{second pin}\\ \hline
 \text{source}& i& z\\
 \text{target}& y& i
\end{array}
\]
The source automorphism group is $(G_i)_z$ and the target
automorphism group is $(G_i)_y$. Both are computable from the
known generators. Had we simply pinned $i$ to $y$, the target
group might have required knowledge of the very group being
constructed.

Compute the two orders and discard a comparison if they are
unequal, since an isomorphism conjugates the groups. Otherwise
the question meets both promises. In the common-order version
we still compute generators internally, sending only the order.
A positive answer means precisely that a map with the prescribed
correspondences exists.

To recover a map after a positive answer, take an unpinned source
vertex and try unused target images in increasing order. The two
new exact groups are point stabilizers of the current exact groups.
Again skip unequal orders and query only the remaining comparisons.
At least one is positive because the current partial correspondence
extends. Keep the first positive image and iterate. At the end
the pinned bijection is the required map. If no choice of $z$
gave a positive answer, $y$ is unattainable.

For each attainable $y$ let $\rho_y$ be the recovered map. Every
$g\in G_{i-1}$ with $g(i)=y$ satisfies
$\rho_y^{-1}g\in G_i$. Adjoining the $\rho_y$ to the generators
of $G_i$ therefore gives exactly $G_{i-1}$. This completes the
descending induction. At most $N$ representatives are retained
at any step in addition to the previous generators. The loops
over $i,y,z$ and the search pins all have polynomial length.

Finally compute the two groups on the original pair separately.
Reject unequal orders, and otherwise ask one promised question.
This is a smart reduction on every input.
\end{proof}

\begin{remark}
Colors can be removed even for the supplied-group problem. Extend
each generator uniquely through the paths and the added vertices
of Lemma~\ref{lem:color}. Restriction is an inverse homomorphism,
so the supplied lists remain exact. When equality of subgroups as
literal sets of permutations is required, it is more convenient
to keep colors, as in the next result.
\end{remark}

\begin{cor}\label{cor:negative}
For each of the two promises, an unambiguous polynomial verifier
for negative answers exists if and only if $\GI\in\co\UP$. For
colored graphs supplied with generators one can further require
that both groups be the identical permutation subgroup on a
common vertex set.
\end{cor}
\begin{proof}
Use the positive verifier together with the assumed negative
verifier to check all answers in Theorem~\ref{th:pins}. A first
incorrect answer would occur on a promised query, so it cannot
pass verification. On the correct path all certificates are
unique. This proves sufficiency regardless of the behavior of the
verifiers on malformed inputs. Necessity follows by ignoring the
extra information and using the original negative verifier for
ordinary isomorphism after removing colors.

For the additional restriction take two fixed disjoint blocks
carrying $A,B$. In the first graph tag them red and blue, and
in the second graph blue and red, retaining the original colors
as part of each tag. On both sides the group on the fixed vertex
set is exactly $\Aut A\times\Aut B$. Supply the same generating
list for it on both sides. A comparison must exchange blocks.
It succeeds exactly when $A\iso B$, since an isomorphism in one
direction supplies its inverse in the other. Apply this to every
promised query of the reduction.
\end{proof}

\section{An exponential gap with a specified lower order}\label{sec:gap}

The promise in Theorem~\ref{th:one} conceals the integer $u$.
Suppose instead that the smaller candidate order is supplied and
that the two possible orders are very far apart. The difficulty of
certifying the smaller one still has an exact description. We give
the result for two independent exponents, one for the gap and one
for the connectivity deficiency.

\begin{thm}\label{th:gap}
Fix rationals $0<\alpha,\epsilon<1$, integers $M\ge2$ and $b$,
and a prime $p$. Let $Z$ be a graph on $N$ vertices with diameter
two, connectivity at least $N-N^\epsilon$ and
$\tau(Z)\equiv b\bmod M$. Given also positive binary integers $m,t$
with $m$ a square and $t>N^{1-\alpha}$, suppose that
\[
                       a(Z)=m\qquad\text{or}\qquad a(Z)=p^t m.
\]
There is a polynomial-time unambiguous verifier on this promise
accepting precisely the smaller order if and only if
$\GI\in\co\UP$.
\end{thm}

A large numerical separation might be expected to make rough
estimates sufficient. The obstruction here is the orientation of
the desired certificate. A large subgroup lower-bounds the order.
An upper bound must also rule out additional automorphisms. We
will derive the required negative certificates using the exact
common order in a two-pin comparison.

\begin{lem}[Replication]\label{lem:replicate}
Given a graph $D$ without isolates, on $s\ge2$ vertices, and a
positive integer $t$ in unary, one can construct a graph $Z$
satisfying
\[
 a(Z)=a(D)^t,\qquad N\equiv-1\pmod M,\qquad
 \tau(Z)\equiv b\pmod M .
\]
It has diameter two, $N\ge t$ and, for a constant depending only
on the fixed parameters,
\[
   N\le C t(s+\log(t+2)),\qquad
   \kappa(Z)\ge N-C(s+\log(t+2)).
\]
\end{lem}
\begin{proof}
Use the graph $J$ of Section~\ref{sec:join}. Construct $t$ rigid
trees $T_i$ of common size $l>\max\{s,|J|\}$ with
$l\equiv-s\bmod 2M$. This is exactly the spine construction of
Lemma~\ref{lem:labels}, choosing the final spine length in the
desired residue class instead. Then $l=O_M(s+\log(t+2))$.

For each $i$ take $H_i=D\sqcup T_i$. The last component is
uniquely largest, and therefore every automorphism acts on the
copy of $D$ alone. No two $H_i$ are isomorphic. Their sizes are
multiples of $2M$. Join the $C(H_i)$ and $J$. The complement
argument from Theorem~\ref{th:resjoin} gives a direct product of
$t$ groups each isomorphic to $\Aut D$, without a permutation
factor. Proposition~\ref{prop:mod} gives the congruences.
The largest part has size $2(s+l)$. Deletion of fewer than
$N-2(s+l)$ vertices leaves the join connected, proving the
estimates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:gap}]
First suppose $\GI\in\co\UP$. Verify the entire orbit table of
$Z$ by the unique answer certificates of Theorem~\ref{th:up} and
test \eqref{eq:product} against $m$. This does not require writing
down $p^t$ when a binary parameter is large.

Conversely, consider a comparison in the exact common-order
promise of Theorem~\ref{th:pins}. Replace its graphs by the
connected encodings $A,B$ of Lemma~\ref{lem:color}. Write $h$
for the known common order and $\delta=[A\iso B]$. The unmarked
union of $p-1$ copies of $A$ and one of $B$ has order
\[
                         (p-1)!\,h^p p^\delta
\]
by Lemma~\ref{lem:wreath}. Use this union as $D$ in
Lemma~\ref{lem:replicate}. It has no isolates.

Choose an even integer $t$ of polynomial size in $s=|D|$ so that
\begin{equation}\label{eq:large}
              t>N^{1-\alpha},\qquad 2(s+l)\le N^\epsilon .
\end{equation}
For existence, let $t$ be twice $(s+2)^d$ for any fixed integer
$d$ satisfying $d\alpha>1-\alpha$ and $d\epsilon>1$.
The upper bound on $N$ is $O_d(s^{d+1})$ as $s$ grows, so the
first inequality holds eventually. The lower bound $N\ge t$
and $l=O_d(s)$ give the second. For small $s$ double $t$ until
both inequalities hold. For each fixed $s$ the logarithmic cost
per part is dominated by either positive power of $t$. Only
finitely many starting sizes require a change, and the construction
remains polynomial. The tests in \eqref{eq:large} are effective
by clearing the fixed denominators of the exponents.

The output order equals $mp^{t\delta}$ with
\[
                            m=((p-1)!\,h^p)^t .
\]
This is a square because $t$ is even. Its binary length is
polynomial in the input size. The smaller-order verifier is exactly
a negative verifier on the common-order promise. Apply
Corollary~\ref{cor:negative}.
\end{proof}

\begin{cor}
On the same family of graphs, the existence of a verifier that
accepts uniquely at $a(Z)=m$ and has no accepting certificate
when $a(Z)>mp^{N^{1-\alpha}}$ is equivalent to
$\GI\in\co\UP$. No requirement between those cases is needed.
\end{cor}
\begin{proof}
The two outputs in the reduction of Theorem~\ref{th:gap} lie in
the specified cases. In the other direction unique verification
of the exact order suffices.
\end{proof}

There is a useful distinction between this promise and the
antichain in Theorem~\ref{th:antichain}. The two possible orders
here are comparable under divisibility. Even an arbitrarily large
ratio leaves the smaller candidate compatible with a proper
subgroup of the larger one. This is precisely the situation in
which the antichain argument supplies no upper bound.

\section{When the orbit actions are cyclic}\label{sec:cyclic}

The exact-group reduction permits a comparison with the extreme
case $a(X)=1$. Call a graph \emph{rigid} if this equality holds.
The rigid isomorphism promise requires both input graphs to be
rigid. Let $\GA$ ask whether a graph admits a nonidentity
automorphism. The smart reduction between these problems in
\cite{allender} sharpens the reduction in \cite{kstbook}.

We consider the promise that the full automorphism group of each
input induces a cyclic permutation group on every one of its
vertex orbits. The actions on different orbits need not be
independent. In particular there is no promise that a single
permutation generates the full group. The joint action is a
subgroup of a product of cyclic groups, and hence abelian. For
the structure of abelian permutation groups in graph representations
see Grech and Kisielewicz \cite{grech}.

\begin{thm}\label{th:rigid}
Under the cyclic action promise, graph isomorphism is equivalent
to $\GA$ by smart polynomial-time Turing reductions. No generators
need be supplied.
\end{thm}

The proof first uses exact generators to produce a rigid relational
structure. Its nodes record the orbits on ordered pairs. Independent
choices of origins are allowed in many copies of small quotients.
The essential issue is to recover compatible choices from an
arbitrary isomorphism of the structures.

\subsection{Pair orbits and cyclic quotients}

Fix a colored graph $X$, let $G=\Aut X$, write $O_i$ for the
vertex orbits and let $A_i$ be the induced permutation group on
$O_i$. A transitive abelian permutation group acts regularly.
Indeed a point stabilizer fixes every translate of the point and
therefore fixes the entire orbit. Thus we may choose an origin in
$O_i$ for purposes of proof and identify it with the additive
cyclic group $A_i$. No such origins will be named globally in
the structure.

Let $D_{ij}$ be the image of $G$ in $A_i\times A_j$, with the
diagonal image used for $i=j$. Its two projections are surjective.
An \emph{orbital} from $i$ to $j$ is a $G$-orbit on $O_i\times O_j$.
After choosing origins, these orbitals are precisely the cosets of
$D_{ij}$. Put
\[
         Q_{ij}=(A_i\times A_j)/D_{ij},\qquad
         m_{ij}=|Q_{ij}|.
\]
Either coordinate surjects onto $Q_{ij}$. To see this for the
first coordinate, subtract from any pair an element of $D_{ij}$
having its second coordinate. In particular $Q_{ij}$ is cyclic,
$m_{ij}$ divides both $|O_i|$ and $|O_j|$, and $m_{ii}=|O_i|$.

For each divisor $d$ of $|O_i|$ let $O_i^d$ be the set of blocks
obtained by taking orbits of the unique subgroup of $A_i$ of
index $d$. This quotient set has $d$ points. If $e\mid d$ there
is a natural map $O_i^d\to O_i^e$.

\begin{lem}\label{lem:matching}
If $d\mid m_{ij}$, every orbital from $i$ to $j$ projects to the
graph of a bijection $O_i^d\to O_j^d$. For $i=j$, these graphs
are exactly the translations of the cyclic group of order $d$,
allowing repeated projected graphs. A pair belongs to a specified
orbital if and only if its projections lie in the corresponding
graphs for each maximal prime power dividing $m_{ij}$.
\end{lem}
\begin{proof}
Map $Q_{ij}$ onto its quotient of order $d$. The two coordinate
maps to this smaller quotient are onto and induce bijections from
the respective groups of order $d$. In these coordinates membership
in the prescribed quotient coset means that the sum of the two
images has a given value. Each first point determines exactly one
second point. The original orbital covers every first point by
transitivity, so its projection is the entire matching. On a
diagonal block the condition is simply a fixed difference.

Finally, equality of two elements of a finite cyclic group can
be checked in the quotients of maximal prime-power orders by the
Chinese remainder theorem. For $m_{ij}=1$ the condition is vacuous
and there is just one orbital.
\end{proof}

\subsection{Constructing the comparison}

Start with common nodes for all vertex orbits and all orbitals.
These nodes have types, with vertex orbit sizes and colors recorded.
For each orbital record the ordered pair of orbit nodes it joins
and whether its pairs are adjacent. Adjacency is constant on each
orbital. The common nodes have no additional names that would
prevent an isomorphism from permuting them.

For each prime power $d>1$ occurring as a divisor of an orbit size
form an auxiliary undirected graph with vertices $i$ for which
$d\mid |O_i|$ and with an edge $ij$ whenever $d\mid m_{ij}$.
The numbers $m_{ij}$ are symmetric by reversing ordered pairs.
Include all loops. For each connected component $W$ of this
auxiliary graph and each choice of root $r\in W$ perform the
following construction.
\begin{enumerate}
\item Add a copy node of color $d$ linked to the root orbit $r$.
For every $i\in W$ add a separate copy of $O_i^d$, linking each
point both to the copy node and to the common orbit node $i$.
\item Mark a single arbitrary point of the copy of $O_r^d$.
\item For every ordered edge $ij$ in $W$ record each matching of
Lemma~\ref{lem:matching} by triples consisting of its common
orbital node and its ordered pair of points in this copy.
\end{enumerate}
All copies share the common nodes. Only the points and their marks
are local to a copy. Using every root avoids the need for an
invariant choice of one vertex of a component.

When generators are given, orbitals can be computed by taking
orbits of ordered pairs under the generators. Each $A_i$ has size
$|O_i|$ and can be enumerated by closure on its orbit. Its quotient
blocks can be computed by enumerating the relevant subgroup.
All indices, quotient sizes, numbers of roots, and numbers of
orbitals are polynomially bounded by the graph size. The relations
have arity at most three. Thus even explicitly listing every copy
and its tuples takes polynomial time.

\begin{lem}\label{lem:forward}
Every isomorphism of two input graphs induces an isomorphism of
their constructed structures.
\end{lem}
\begin{proof}
The given map conjugates the full groups, thus identifies all
orbits, orbitals and canonical quotient blocks. It carries auxiliary
components to components and roots to roots. In each resulting
target copy one can postcompose the point maps by a single target
graph automorphism to align the marked root point, by transitivity.
This automorphism fixes every common orbit and orbital as a set.
It therefore preserves all matching labels. These adjustments can
be made independently in different copies.
\end{proof}

\subsection{Recovering the full graph}

\begin{lem}\label{lem:recover}
An isomorphism of the constructed structures induces on the common
nodes the action of some graph isomorphism.
\end{lem}
\begin{proof}
The map on common nodes identifies the auxiliary graphs, since
$m_{ij}$ counts the orbitals with the designated ordered endpoints.
For each component at each prime power take the point maps from
one of its copies. They carry the projected matchings to those
of the prescribed target orbitals. We now adjust these maps,
retaining that property but no longer requiring preservation of
the chosen root marks.

Fix a prime and proceed through its powers in increasing order.
At level $d$ each point map conjugates the whole translation group
on its quotient set to the target translation group, by the loop
matchings. If $e=d/p>1$, it descends to level $e$, since the blocks
of the subgroup of order $p$ are intrinsic to this cyclic action.
The descended maps carry each matching on an edge of the
$d$-component to the prescribed matching at level $e$. Indeed
projection from level $d$ to $e$ takes the full matching of an
orbital onto its lower matching.

A component at level $d$ lies in a single component at level $e$.
The previously chosen maps there and the descended maps may
disagree. At one orbit in the higher component pick one lower
point. Postcompose all maps of this higher component by a single
target graph automorphism making the two images of this lower
point agree. Such an automorphism exists by transitivity on the
target orbit and fixes all common labels. The loop translations
now force agreement on the entire lower quotient at that orbit.
For an edge to the next orbit one perfect matching forces agreement
at every point of that next quotient. Connectedness propagates
agreement across the higher component. This gives compatibility
with the previous level, hence with all earlier levels by induction.
Components that split at a higher power can be adjusted independently.

Finally the projections of each orbit to its quotient sets of
maximal prime-power sizes give a bijection onto their product.
This follows from the Chinese remainder theorem after choosing
temporary origins. Use the product of the coherent maps to obtain
a vertex bijection on each orbit. Singletons have a unique map.
For each ordered pair of vertices all projections required in
Lemma~\ref{lem:matching} now have the prescribed orbital labels,
including those at smaller powers by compatibility. The vertex
bijection realizes the common-node correspondence and preserves
both adjacency and colors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rigid}]
Apply Lemma~\ref{lem:recover} to a structure automorphism. The
recovered map belongs to the full group $G$ and so fixes every
orbit and orbital setwise. All common nodes are fixed. The root
and level determine each copy, so its marked point is fixed.
The images of the marked point under all loop translations
are then fixed because the matching labels are fixed. Edge matchings
then force all points in the copy to be fixed. Hence the structure
is rigid.

Encode each relation by one vertex per tuple with a distinct node
type for that relation, and a position vertex of the appropriate
type between the tuple and each argument. Use disjoint types for
original elements and auxiliary vertices. Uniqueness of tuples
in a relation ensures unique extension of isomorphisms, even with
repeated arguments. Remove colors by Lemma~\ref{lem:color}.
The resulting graphs are rigid and the two lemmas prove correctness
of their comparison when the exact groups are known.

For arbitrary inputs satisfying the promise use
Theorem~\ref{th:pins}. Every intermediate pinned graph still
satisfies the promise, since a subgroup on each smaller orbit
acts through a restriction of a subgroup of the original cyclic
image. The reduction supplies the exact generators at each
question. Replace each such question by the rigid comparison just
constructed. A pair of connected rigid graphs is isomorphic exactly
when its disjoint union admits a nonidentity automorphism. This
gives the forward reduction to $\GA$.

Conversely the smart reduction of \cite[Section 3]{allender}
from $\GA$ to rigid comparisons uses only graphs with trivial
orbit actions. They satisfy the present promise.
\end{proof}

\section{Scope of the classification}

Two choices in the proof delimit the results. First, cancellation
controls residues even at fixed small primes. It cannot distinguish
a zero valuation from a large positive multiple of the modulus.
Accordingly the proof leaves the fixed divisibility questions of
\cite{abl} separate. Second, the weight substitution in
\eqref{eq:weight} depends on the depth after negations reach the
leaves. An arbitrary polynomial-time computation on the residue
word can express the complete parallel-query problem of
Section~\ref{sec:parallel}. An extension of the shallow upper
bound to all of these predicates would imply $\LG=\TT$.

The comparison with rigid graphs gives another boundary. Cyclic
orbit actions allow a canonical quotient at every divisor of an
orbit size. On a regular elementary abelian orbit of rank two,
for example, several subgroups can have the same prime index.
The descent in Lemma~\ref{lem:recover} would then require a method
of matching those quotients coherently. No reduction for general
abelian actions follows from that lemma. Likewise none of the
certificate equivalences establishes unconditional membership of
$\GI$ in $\UP$ or in $\co\UP$.

\end{document}